\ifdefined\pdftrailerid\pdftrailerid{}\fi
\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype,booktabs}
\usepackage[left=1in,right=1in,top=.9in,bottom=.92in]{geometry}
\usepackage{graphicx,caption,needspace}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Attainment of hidden entropy production by a stationary Markov semigroup},pdfauthor={Mark Gladden - Astra models},pdfsubject={Stationary hidden Markov semigroups and entropy production},pdfkeywords={entropy production; hidden Markov process; stationary semigroup; directed tree; convex relaxation; Skorokhod convergence}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\D}{\mathrm D}
\newcommand{\KL}[2]{\D(#1\mathbin\Vert #2)}
\newcommand{\tr}{\mathsf T}
\newcommand{\one}{\mathbf 1}
\newcommand{\sfd}{\sigma_{\mathrm{fdd}}}
\newcommand{\sse}{\sigma_{\mathrm{sem}}}
\newcommand{\sj}{\sigma_{J_1}}
\newcommand{\dt}{\mathrm d}
\newcommand{\Pa}{\mathcal P}
\newcommand{\eps}{\varepsilon}
\title{Attainment of hidden entropy production\\by a stationary Markov semigroup}
\author{Mark Gladden - Astra models\\[2pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
What is the least entropy production of a stationary finite-state continuous-time Markov chain whose observations approximate a prescribed law? For a stationary, stochastically continuous process on a finite alphabet, take the lower semicontinuous envelope for convergence of all observed finite-dimensional laws. With deterministic readout and the identity reversal on hidden states, this value, if finite, is attained by an exact stationary Markov semigroup. Its state space can be chosen compact metrizable, its readout continuous, and its semigroup strongly continuous on \(L^2\). The value is the supremum of finite convex programs on directed trees. Subdivision of a timed edge must preserve the law of the surrounding branches. A four-state example satisfies subdivision on chronological paths but fails it at a fork. Rooted observation probabilities generate the state on which continuity follows. At finite cost the relative entropy of the hidden rational-time skeleton against its reversal equals the cost times the window length for each rational length. For finite-alphabet targets with c\`adl\`ag paths, local weak Skorokhod \(J_1\) convergence gives the same optimal cost; a given approximating sequence need not converge in both senses. No finite-state optimizer is asserted.
\end{abstract}

\section{An observation that cannot see a failed composition}
A sensor with labels 0 and 1 records a stationary signal. There may be many more than two states in the system behind it. Suppose that every chronological record, at every choice of measurement times, is consistent with a two-state Markov chain. This need not tell us that a proposed family of hidden transition kernels composes in time. Imagine instead two conditionally independent runs starting from the same unobserved state. In the four-state example of Section~\ref{sec:twin} (Figure~\ref{fig:fork}), the probability that both runs end at label 1 is \(77/256\). Replacing one run by its two successive half-steps makes the probability \(74/256\), even though no chronological label sequence distinguishes the two specifications. The branches in this test are mathematical extensions of the data. A sensor does not have to perform it.

\begin{figure}[!ht]
\centering\includegraphics[width=\linewidth]{figures/fork.pdf}
\caption{The same two endpoint observations, with one arm subdivided. Numbers on the arrows are durations; the \(1\) beside each terminal dot is an observed label. The root is uniform on the four hidden states, and the open midpoint is unobserved. The event probabilities differ by \(3/256\), even though chronological records agree.}
\label{fig:fork}
\end{figure}

We ask for the least dissipation compatible with a signal when an approximating machine may change size and speed without bound. A price for each hidden state or a fixed dimension would give a different problem. Finite machines need not converge as generators, and separately fitting machines on finer time grids need not produce one time evolution. We instead complete the observed probabilities on finite trees, including the requirement exposed by the two runs. We recover each endpoint state from its own label and empirical limits on countably many branches \emph{away from the edge}. Reversing or subdividing the edge leaves these data and their interpretation unchanged. This lets us transfer both a relative entropy budget and the law of addition of time to a common state space.

\Needspace{6\baselineskip}The final difficulty is continuity. An unobserved coordinate could reset to an independent equilibrium sample at every positive time. It would have zero entropy production and could destroy strong continuity without changing any observation. We use exactly the coordinates supplied by the tree construction, and prove that their bounded products lie in a common forward and backward continuity space. Finite partitions of the resulting semigroup then supply the converse approximation.

\subsection*{Related work}
Aldous \cite[Definition 13.16 and Corollaries 13.19--13.20]{aldous} identifies observations of a stationary reversible discrete-time Markov chain with restrictions of invariant tree laws to a line. This class is weakly closed. His tree representation recovers the directing measure without using the branch leading to a chosen neighbor \cite[Theorem 13.5 and Lemmas 13.6--13.7]{aldous}. For finitely many infinite classes with a joint law invariant under separate within-class permutations, Graham \cite[Theorem 3]{graham} proves that, given their directing measures, the classes are independent and each class is an i.i.d. sample from its own directing measure. Here the branches have countably many types, indexed by direction and duration. The same off-edge observations must determine the endpoint states under reversal and subdivision.

Branching tests can distinguish processes with identical traces: van Breugel et al.\ \cite[Example 38 and Theorem 39]{breugel} give such a pair and characterize bisimilarity for action-labelled Markov processes. Our fork tests a different identity: whether replacing one duration by two successive durations preserves the surrounding law. Other related constructions include rooted tree functions for graphons \cite{grebik}, compact limits of operators on varying probability spaces \cite{backhausz}, and replicated tests for causal compatibility \cite{inflation}.

In contemporaneous work, Schubr \cite[Theorem 11.1]{schubr} treats equilibrium excursion data: the two endpoint marks and the duration between them. For normalized nonnegative symmetric kernels with finitely many positive decay rates and positive integrated row sums, he characterizes the entrywise \(L^1\) closure of finite detailed-balance occurrence kernels by a representation using a strongly continuous, self-adjoint substochastic semigroup. The proof takes a limit of rational-time tests and recovers finite approximants by compressing a time step. Here the data specify all chronological observations; the directed-tree programs must also recover a sharp entropy bound at positive cost.

Skinner and Dunkel \cite{skinner} bound hidden dissipation from partial steady-state information. For stationary ergodic c\`adl\`ag targets, Aznagulov \cite[Theorems A, B and D]{aznagulov} proves closure of bounded-dissipation laws of irreducible chains under a state-count bound, obtains attainment with a positive price per state when an exact finite realization has finite cost, and bounds exact finite costs using observed sojourns. Wang \cite[Theorem 1]{wang} constructs a time-reversal invariant binary signal for which the robust cost under bounded-window path tests is positive and strictly below the exact finite infimum, for irreducible finite chains with reciprocal support. Our minimum is for the unpriced relaxation over finite models and is attained by a possibly infinite-state semigroup, not necessarily by a finite machine. For stationary Markov processes with continuous paths, the linear dependence of path relative entropy on window length and the small-lag kernel formula are given in Da Costa and Pavliotis \cite[Theorem 2.5 and Proposition 2.10]{dacosta}. Section~\ref{sec:skeleton} uses only the hidden rational-time coordinates, without a hidden path-regularity assumption.

\section{Definitions and the variational theorem}
Fix a finite discrete set \(A\) and a stationary \(A\)-valued process \(Y=(Y_t)_{t\in\R}\) with \(\PP(Y_h\ne Y_0)\to0\) as \(h\to0\). Only its finite-dimensional laws are needed until Section~\ref{sec:path}. A finite model is a stationary continuous-time Markov chain (CTMC) with generator \(Q\), stationary probability \(\pi\), and deterministic instantaneous readout \(f\) into \(A\). We allow reducible chains and discard zero stationary mass states. All hidden states are unchanged by time reversal. With natural logarithms and \(a\log(a/0)=+\infty\) for \(a>0\), its cost per unit time is
\begin{equation}\label{eq:rate}
 \sigma(Q,\pi)=\sum_{i\ne j}\pi_i Q_{ij}
       \log\frac{\pi_iQ_{ij}}{\pi_jQ_{ji}} .
\end{equation}
A term with zero numerator is zero. We often suppress \(\pi\). The robust cost under convergence of finite-dimensional distributions (fdd), \(\sfd(Y)\), is the lower semicontinuous envelope: take the supremum over finite-dimensional neighborhoods of \(Y\) of the infimum of~\eqref{eq:rate} over finite models whose outputs lie in the neighborhood. Equivalently one can use the infimum of the limiting inferior over convergent sequences in the theorem below: lower bounds hold for neighborhoods and the upper bound supplies an explicit sequence. A neighborhood tests finitely many observations to positive tolerance. There are no uniform bounds on rates, activity or state count.

An exact semigroup model uses the same identity reversal (no parity involution), a standard Borel probability space \((E,\pi)\), a stationary conservative Markov semigroup \((P_t)_{t\ge0}\) strongly continuous on \(L^2(\pi)\), and a measurable \(f:E\to A\). Its stationary Markov finite-dimensional laws, read through \(f\), must equal those of \(Y\). Write
\begin{equation}\label{eq:cost}
 F_t(\dt x,\dt y)=\pi(\dt x)P_t(x,\dt y),\qquad
 c(t)=\KL{F_t}{F_t^{\tr}},\qquad
 \sse(P)=\sup_{t>0}\frac{c(t)}t .
\end{equation}
Transposition swaps coordinates. The stationary adjoint \(P_t^*\) has coupling \(F_t^\tr\). Kernels at a fixed time are defined up to stationary null sets. Composition means an operator identity, not a simultaneous pointwise transition identity for every time and every starting state. For finite chains of finite cost, \eqref{eq:rate} and \eqref{eq:cost} agree, as we show in Section~\ref{sec:skeleton}.

\Needspace{12\baselineskip}\begin{theorem}[Attainment and finite tests]\label{th:main}
Let \(Y\) be as above. The finite convex programs of Section~\ref{sec:program} have nondecreasing values \(\beta_n(Y)\) with
\[
                    \sup_n\beta_n(Y)=\sfd(Y).
\]
When this value is finite, it equals the minimum of \(\sse(P)\) over exact semigroup models. A minimizing space can be chosen compact metrizable with a continuous readout and a stochastically continuous stationary hidden process. If the value is infinite, no exact semigroup model has finite cost. For a finite-cost model, the relative entropy of its stationary hidden rational-time skeleton on \([0,T]\) against its time reversal is \(T\sse(P)\) for each positive rational \(T\).
\end{theorem}
\begin{corollary}\label{cor:zero}
The robust cost is zero exactly when one stationary reversible strongly continuous semigroup realizes the law. In that case the finite approximants can themselves all be reversible.
\end{corollary}
The assertion is about stationary laws. We do not obtain a bounded generator, finite hidden activity, Feller continuity, the strong Markov property or c\`adl\`ag hidden paths.

\section{The observable convex programs}\label{sec:program}
Give each edge of an abstract finite tree an arrow and a duration in \(\Q_{>0}\). For such a tree \(T\), the variable \(\mu_T\) is a probability vector on \(A^{V(T)}\). Write \(T^e\) for the same tree with only the arrow on \(e\) reversed. A completion with budget \(S\ge0\) obeys the following conditions.
\begin{enumerate}
\item Transport by a directed duration-preserving isomorphism transports the law. Marginalization to a connected subtree gives its assigned law.
\item On a forward path with increments \(t_1,\ldots,t_k\), the law is that of \((Y_0,Y_{t_1},\ldots,Y_{t_1+\cdots+t_k})\).
\item Replace any edge \(u\to v\) of duration \(s+t\) by consecutive edges \(u\to w\to v\) of durations \(s,t\). After marginalizing the new vertex \(w\), the joint law on \emph{all} old vertices remains \(\mu_T\). In particular, every branch attached at an old vertex is retained. This does not contract forks or colliders.
\item For each edge \(e\) of duration \(t_e\),
\begin{equation}\label{eq:budget}
                    \KL{\mu_T}{\mu_{T^e}}\le t_e S .
\end{equation}
\end{enumerate}
Use vertex sets of at most \(n\) canonically numbered vertices and reduced durations \(a/b\) with \(\max(a,b)\le n\). Include the above constraints whenever all their variables occur, transporting numbered marginals in the obvious order. Minimize \(S\) to get \(\beta_n\), with infinity for no finite feasible value. The only prescribed data are the chronological marginals. No conditional independence is imposed in these programs. All constraints other than the relative entropy bounds are affine, and relative entropy is jointly convex and lower semicontinuous. Each level is a finite convex problem, not necessarily an efficient one.

\begin{lemma}\label{le:compact}
\(B=\sup_n\beta_n(Y)\le\sfd(Y)\). If \(B<\infty\) there is a complete family with budget \(B\).
\end{lemma}
\begin{proof}
For a finite model generate hidden states on a tree starting with \(\pi\) at any root. A step from parent to child uses \(e^{tQ}\) along an arrow and its stationary adjoint against an arrow. The stationary endpoint coupling makes the result independent of rooting. The semigroup law gives the subdivision rule. For an edge flip the full hidden law has the same conditional law of its two side trees given the edge endpoints. Only the endpoint coupling changes, from \(F_t\) to its transpose. Hidden tree divergence thus equals \(c(t)\), and reading the labels can only reduce it.

For a finite chain, \(c(t)\le t\sigma(Q)\). Indeed, the stationary reverse generator has off-diagonal rates \(Q^*_{ij}=\pi_j Q_{ji}/\pi_i\) and the same escape rates by stationarity. The log likelihood ratio on a trajectory is the sum of the log forward/reverse rate ratios over its jumps. The mean number of \(i\to j\) jumps in time \(t\) is \(t\pi_iQ_{ij}\), giving \(t\sigma(Q)\). Keep just the endpoints and apply data processing. If a positive flux lacks reverse support the asserted bound is automatic.

For a fixed level, convergent chronological data and bounded near-optimal budgets admit a convergent subsequence of all auxiliary probability vectors. The constraints persist, proving lower semicontinuity in the finite data and the desired lower bound by the neighborhood definition. The exhaustion is nested under restriction. If \(B<\infty\), take feasible families with costs at most \(\beta_n+1/n\). Extract successively on the countably many trees and take a diagonal subsequence. Every constraint among finitely many trees eventually occurs and passes to the limit. This does not require the original optimizers to agree.
\end{proof}

\section{A common state on the timed tree}\label{sec:state}
We now describe the part of the construction in which a hidden state can be recovered without looking toward its neighbor. Let \(U\) be a countable tree with infinitely many incident edges of each type \(\alpha=(\pm,t)\) at every vertex, with sign indicating outgoing or incoming and \(t\in\Q_{>0}\). Build it recursively from a root. An isomorphism of finite rooted patterns extends by matching the remaining neighbors of each type recursively. Removing finitely many neighbor branches does not change the rooted isomorphism type. Every finite timed directed tree embeds in \(U\).

For finite vertex sets the connected hull is finite, so subtree consistency gives a Kolmogorov law of observations \((X_v)\) on \(A^{V(U)}\). This law is invariant under each arrow- and duration-preserving automorphism. Choose one rooted reference tree \(U_0\) of this type, and denote its compact configuration space by \(\Omega_0\). At a vertex \(v\), each neighbor branch (the component after deleting \(v\), rooted at that neighbor) is a copy of \(U_0\). Use fixed deterministic isomorphisms and enumerate its branch configurations as \(W^\alpha_1,W^\alpha_2,\ldots\) separately for each type.

\Needspace{10\baselineskip}\begin{lemma}[Canonical branch coordinates]\label{le:state}
Let \(\nu_v^\alpha\) be the empirical directing probability measure of the type-\(\alpha\) sequence. Then \(Z_v=(X_v,(\nu_v^\alpha)_\alpha)\) takes values in a common compact metrizable space, with stationary marginal \(\pi\). Given \(Z_v\), the branch configurations are jointly independent, with branch law \(\nu_v^\alpha\) for type \(\alpha\). Each \(Z_v\) can be computed from the root observation and all but any prescribed finite set of branches. For each fixed deterministic re-enumeration and choice of identifying isomorphisms the coordinates agree almost surely.
\end{lemma}
\begin{proof}
Within each type the sequence is exchangeable, so de Finetti's theorem gives its almost-sure empirical measure, determined by countably many clopen cylinders. To identify the \emph{joint} conditional law across types, multiply any product of finitely many bounded branch cylinder tests by a bounded function of \(Z_v\). Permute their distinct indices independently within each used type. Averaging over the first \(N\) indices does not change the expectation. Sampling with rather than without replacement changes this average by at most a constant times \(1/N\), the probability bound for a collision among finitely many indices. With replacement it factors into empirical averages. Let \(N\to\infty\) and apply bounded convergence, then the monotone-class theorem. This gives the asserted product, conditional on the entire vector \(Z_v\). The directing measures themselves need not be independent.

A rooted automorphism \(g\) acting inside just one branch extends to an automorphism of \(U\). It changes at most one sample in one empirical list, leaving \(Z_v\) fixed. Testing invariance against every bounded function of \(Z_v\) gives \(\nu_v^\alpha(C)=\nu_v^\alpha(g^{-1}C)\) almost surely for a cylinder \(C\). Choose a single automorphism for each pair of isomorphic finite embedded rooted patterns and intersect the resulting countably many full-measure events. This gives invariance under all rooted automorphisms on all cylinders. It avoids intersecting exceptional sets over the automorphism group.

Let \(M\subset\Pa(\Omega_0)\) be the set of rooted-invariant measures. The cylinder equalities are closed in the weak topology, hence \(E=A\times\prod_\alpha M\) is compact metrizable and standard Borel. The readout is first-coordinate projection. Changing branch identifications applies a possibly different deterministic rooted automorphism in each branch. Given the original \(Z_v\), its branches are independent and the relevant conditional measure is invariant under each of these maps. The conditional strong law gives exactly the original empirical limits on the countable determining cylinders, also after a deterministic reordering. Removing finitely many samples cannot change those limits. Transitivity and this coordinate agreement imply a common law \(\pi\); only countably many changes need be used at once.
\end{proof}

For any component of \(U\setminus\{v\}\) and any vertex \(x\) in it, omit at \(x\) its unique branch towards \(v\). Then \(Z_x\) is a function of the observations of that component. Countability makes these agreements simultaneous. Consequently the entire hidden fields on the branches at \(v\) are independent given \(Z_v\). Disintegrating the joint law on an arrow of duration \(t\) gives a stationary kernel \(P_t\) on \(E\). In the opposite traversal direction use \(P_t^*\). To see the full factorization, remove a leaf \(w\) of a finite hidden tree and let \(v\) be its neighbor. Each remaining state other than \(Z_v\) is readable in a branch at \(v\) not containing \(w\). Thus, given the remaining states, \(Z_w\) has its conditional law given \(Z_v\) alone: the edge kernel or its adjoint according to direction. Peeling leaves toward any chosen root gives the Markov product on the tree, with root law \(\pi\). At this point \(P_t\) denotes a family indexed by positive rational times, not yet a semigroup.

\section{Reading both endpoints without the connection}
\begin{proposition}[Entropy and time addition]\label{pr:endpoints}
For the kernels above, \(c(t)\le tB\) and \(P_{s+t}=P_sP_t\) in \(L^2(\pi)\) for all positive rational \(s,t\).
\end{proposition}
\begin{proof}
First fix an arrow \(u\to v\) of duration \(t\) in \(U\). Keep every observation in its original coordinate set and reverse only this arrow to obtain another homogeneous tree. Cutting the central edge gives two \emph{identical} off-edge rooted components in the two graphs. Use identical identifications, enumerations and a common fallback if empirical limits fail. The two endpoint states computed from these components are given by one measurable map on observations. By Lemma~\ref{le:state} its law is \(F_t\) for the first orientation and \(F_t^\tr\) for the second. The infinite observation laws restrict to \(\mu_T,\mu_{T^e}\) along an increasing finite connected exhaustion containing the edge. Relative entropy on the generated field is the supremum of its restrictions (by the finite-partition or variational characterization). Data processing and \eqref{eq:budget} therefore bound \(c(t)\) by \(tB\). Conversely, conditional on the endpoint states, the remaining trees use identical kernels for both orientations. The divergence of any finite observed tree across a flip is thus at most \(c(t)\). In particular there is no loss in the supremum over finite decorations of this single edge.

Next fix two infinite endpoint decorations, each carrying all side-branch types with infinite multiplicity. Join them on one graph by an edge of duration \(s+t\), and on another by two forward edges of durations \(s,t\) through a midpoint. Add all missing side branches at the midpoint to realize the second graph as a homogeneous tree; none of those branches is retained when comparing endpoint decorations. The common endpoint maps ignore the entire connection (Figure~\ref{fig:endpoints}). Every pair of finite endpoint decorations has the same law on the two graphs: take connected hulls including the connection, discard unused midpoint branches, and apply contextual subdivision, summing over the midpoint label. Cylinder uniqueness gives equality on all side observations. The common endpoint maps therefore have the same joint law. By the hidden Markov tree law these are \(\pi(\dt x)P_{s+t}(x,\dt y)\) and \(\pi(\dt x)(P_sP_t)(x,\dt y)\). Their equality gives the assertion. Set \(P_0=I\).
\end{proof}

\begin{figure}[!ht]
\centering\includegraphics[width=\linewidth]{figures/endpoints.pdf}
\caption{Reading endpoints from the same side data before and after subdivision (schematic for Proposition~\ref{pr:endpoints}). Shading marks the off-connection observations used to recover the endpoint states. Each side represents infinitely many branches of every type; their directions and durations are suppressed. The inserted midpoint and its side branches are not used by either endpoint map.}
\label{fig:endpoints}
\end{figure}

\subsection{Four states with matching chronological records}\label{sec:twin}
Take uniform mass on four states with labels \((0,0,1,1)\). Let \(\Pi\) have all entries \(1/4\), and set
\[
 \begin{gathered}u=(1,-1,1,-1)^{\tr},\qquad v=(1,1,-1,-1)^{\tr},\qquad H=uv^{\tr},\\
 B_p=pI+(1-p)\Pi,\qquad K_p=B_p+(1-p)H/8 .\end{gathered}
\]
For \(p\in(0,1]\) the kernels \(K_p\) are nonnegative and doubly stochastic. Use \(p(t)=2^{-t}\) to measure a half-decay time in units of one. A filtering row initially uniform on each label class annihilates \(H\), since \(u\) sums to zero in each class. Both multiplication by \(B_p\) and restriction to a label preserve this subspace. Starting from stationarity proves by induction that \(K_p\) and \(B_p\) give the same probability to every chronological word for every sequence of lags. But \(H^2=0\) and \(B_pH=HB_p=pH\), so
\[
                   K_{pq}-K_pK_q=\tfrac18(1-p)(1-q)H .
\]
To see the mismatch on observable trees, write \(b=(0,0,1,1)^\tr\), \(d=K_{1/4}b\), \(d'=K_{1/2}^2 b\). At a uniform root, two conditionally independent outgoing arms of duration two have joint end-label-one probability \(d^\tr d/4\). Subdivision of only one arm replaces this by \(d^\tr d'/4\). Direct multiplication gives
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Tested arm & Its end-label-one probabilities & Both ends 1\\
\midrule
Unsplit arm & \(d=(3,9,7,13)^\tr/16\) & \(77/256\)\\
One split arm & \(d'=(4,8,8,12)^\tr/16\) & \(74/256\)\\
\bottomrule
\end{tabular}
\end{center}
The discrepancy is \(3/256\) although all chronological laws coincide. The real semigroup \(B_{2^{-t}}\) is a different lift of those same chronological laws. The example refutes a shortcut to time addition, not existence of a semigroup for these observations.

\section{Strong continuity on the space generated by observations}
\begin{lemma}[Continuity of tree messages]\label{le:cont}
The rational semigroup from Proposition~\ref{pr:endpoints} is strongly continuous at zero along rational times on \(L^2(\pi)\), and so is its adjoint.
\end{lemma}
\begin{proof}
Work first with real functions. For \(g\in L^2(\pi)\) define the mean square increment under its stationary coupling by
\[
 d_h(g)=\int |g(y)-g(x)|^2\,F_h(\dt x,\dt y)
       =2\|g\|_2^2-2\langle g,P_hg\rangle .
\]
Jensen gives \(\|P_hg-g\|_2^2\le d_h(g)\) and the same bound for \(P_h^*\), since the increment is symmetric. Conversely strong convergence to \(g\) for either one forces \(d_h(g)\to0\). Hence a single closed linear subspace \(V\) describes continuity for both as rational \(h\downarrow0\). Closedness follows by contractivity and approximation. It is invariant under each \(P_t\) by commuting within the semigroup, and under each \(P_t^*\) by commuting within the adjoint semigroup. No commutation between forward and adjoint kernels is needed.

If \(a,b\) are bounded, expand the product increment along the coupling to obtain
\[
 d_h(ab)\le2\|a\|_\infty^2 d_h(b)+2\|b\|_\infty^2 d_h(a).
\]
Thus the bounded part of \(V\) is an algebra. It contains constants and the label indicators \(e_i=\one_{\{f=i\}}\), because \(d_h(e_i)\le\PP(Y_h\ne Y_0)\to0\). For a finite rooted tree \(R\) with a prescribed observation at some vertices, let \(H_R(z)\) be the probability of the event given the root state \(z\). For children indexed by \(j\) its recursion is
\begin{equation}\label{eq:message}
 H_R(z)=e(z)\prod_j (P_{t_j}^{\epsilon_j} H_{R_j})(z),
 \qquad P_t^+=P_t,\qquad P_t^-=P_t^* ,
\end{equation}
where \(e\) is the specified root indicator or 1 if unspecified. The recursion follows from branch independence. Induction now puts every such message in \(V\).

For each type \(\alpha=(\epsilon,t)\) and each finite branch cylinder \(C\), the coordinate \(z\mapsto \nu^\alpha(C)\) equals \(P_t^\epsilon H_R(z)\) almost everywhere: both expressions are the conditional probability of that cylinder in a specified branch given the parent state. Here a basic cylinder specifies labels on finitely many vertices; take the hull of those vertices \emph{and the branch root} for \(R\), leaving untested vertices unspecified. General finite cylinders are disjoint unions of these assignments. Thus all these coordinates belong to \(V\). The label indicators and cylinder evaluations are bounded continuous functions separating points of \(E\). The unital algebra they generate is uniformly dense in \(C(E)\) by Stone--Weierstrass, hence dense in \(L^2(\pi)\). We conclude \(V=L^2(\pi)\); complexification gives the same statement for complex functions.
\end{proof}

It matters which space carries the kernels. On two equiprobable states let \(P_t=\Pi\) be the independent reset for every \(t>0\) and give both states the same observation. This reversible semigroup has \(c(t)=0\). For \(g=(1,-1)\), \(\|P_tg-g\|_2^2=1\) for all \(t>0\). Every branch observation is constant, so the support of the canonical state law for this example is one point, and its induced semigroup is the identity.

\begin{proposition}\label{pr:real}
The kernels extend uniquely in the strong operator topology to a stationary Markov semigroup at all real \(t\ge0\), realizing \(Y\) with cost at most \(B\).
\end{proposition}
\begin{proof}
For rationals \(q>r\ge0\), contractivity gives
\(\|P_qg-P_rg\|_2\le\|P_{q-r}g-g\|_2\).
Lemma~\ref{le:cont} gives a unique limit for every rational sequence tending to a real time. The limit operators still preserve positivity, constants and \(\pi\), and strong continuity and composition follow by contraction. The construction for the adjoints gives the adjoints of the limits.

Each such operator is represented by a stationary coupling and thus by a kernel modulo null sets. For example, its action on bounded functions is bounded in the supremum norm modulo \(\pi\), by positivity and preservation of constants. Take a countable rational unital algebra uniformly dense in real \(C(E)\). Outside one null set, the images of its elements under \(P_t\) give point evaluations of a rational-linear functional bounded in norm by one and taking 1 to 1. Extend pointwise by continuity to a positive normalized functional on \(C(E)\); the Riesz representation theorem gives a probability measure at each point. Measurability follows on a countable dense set of test functions. Stationarity and density extend the kernel identity to \(L^2\). This construction is for each fixed \(t\); Kolmogorov consistency for stationary laws only uses finitely many times at once.

The stationary Markov finite-dimensional distributions have a Kolmogorov extension; operator identities suffice because integrating from \(\pi\) makes exceptional kernel values irrelevant at every sampled time. The countable continuous coordinates separating \(E\) can be taken in \([0,1]\). Their differences, summed with weights \(2^{-j}\), give a compatible metric. Each coordinate has mean square increment tending to zero. A finite-head and uniformly small tail estimate proves stationary stochastic continuity in this metric. In particular the finite-valued readout is stochastically continuous. The rational path laws were imposed by the chronology constraints. Approximate any ordered real tuple by rational tuples and use stationary stochastic continuity of both processes and a union bound to identify all real-time observations.

For \(q\to t\) rational, the cell-pair probabilities of \(F_q\) on any finite measurable partition of \(E\) converge to those of \(F_t\), since they have the form \(\langle\one_C,P_q\one_D\rangle\). On the finite table, lower semicontinuity gives the bound \(tB\) for divergence from its transpose. Taking an increasing sequence of partitions generating the Borel field gives \(c(t)\le tB\).
\end{proof}

\section{Cost of the hidden rational skeleton}\label{sec:skeleton}
For any stationary Markov semigroup of finite cost \(C=\sse(P)\), consider the hidden process restricted to increasing times, compared to the law of the time-reversed process \emph{on those same times}. For nonuniform sampling one must reverse the process, not merely reverse a list of labels while leaving the lag order fixed. The reversed transitions are \(P_h^*\). On a grid with increments \(h_i\), the Markov chain rule and stationarity give divergence \(\sum_i c(h_i)\). Keeping only the two endpoints proves \(c(s+t)\le c(s)+c(t)\).
For \(t=kh+r\), \(0\le r<h\), this yields
\[
                      c(t)\le k c(h)+Cr.
\]
Taking the lower limit as \(h\downarrow0\), then the supremum over fixed \(t>0\), gives
\begin{equation}\label{eq:limit}
                        \lim_{h\downarrow0}\frac{c(h)}h=C .
\end{equation}
Figure~\ref{fig:mesh} illustrates this limit for one finite chain.

\begin{figure}[!ht]
\centering\includegraphics[width=\linewidth]{figures/mesh.pdf}
\caption{Endpoint relative entropy per unit time, \(c(h)/h\), at mesh sizes \(h=2^{-m}\) for one stationary four-state CTMC. Its generator is \(2(P_4-I)+(P_3-I)/3+(\Pi-I)/5\), where \(P_4,P_3\) move one step on cycles \((1\,2\,3\,4),(1\,2\,3)\), respectively, and \(\Pi\) is the uniform reset. Dots are numerical evaluations; the dashed line is the chain's entropy production from~\eqref{eq:rate}. This illustrates~\eqref{eq:limit}, not convergence of the convex programs.}
\label{fig:mesh}
\end{figure}

For rational \(T>0\), enumerate the rationals of \([0,T]\). Take increasing finite grids that contain the first \(m\) enumerated points, both endpoints, and all multiples of \(T/2^m\) in that interval. Relative entropy of the full rational skeleton is the supremum of the grid divergences. Each is at most \(TC\), and each is at least the divergence \(2^mc(T/2^m)\) of the contained regular grid. Equation~\eqref{eq:limit} proves equality. This uses neither a path regularity hypothesis for the hidden process nor a local rate formula for its generator.

For a finite CTMC with \(\sigma(Q,\pi)<\infty\), the likelihood calculation in Lemma~\ref{le:compact} gives path divergence \(T\sigma(Q,\pi)\) and hence \(C\le\sigma(Q,\pi)\). On a rational-length window the rational evaluations, including both endpoints, generate the Borel field on c\`adl\`ag path space: they separate paths by right continuity and form a countable family on a standard Borel space. The forward and reversed chains have c\`adl\`ag versions, so restriction to these evaluations preserves their divergence. The skeleton identity therefore gives \(TC=T\sigma(Q,\pi)\).

\Needspace{9\baselineskip}\section{Finite compression and the return to jump processes}\label{sec:compression}
\begin{proposition}
If an exact semigroup model on a standard Borel probability space has cost \(C<\infty\), it admits stationary finite CTMC approximants with costs at most \(C\) and observations converging to \(Y\) in finite-dimensional laws.
\end{proposition}
\begin{proof}
Fix \(h>0\). Choose increasing finite partitions generating the measurable space modulo \(\pi\), each refining the observation partition. Delete null cells. On cells of the \(j\)-th partition put
\[
 \pi_j(U)=\pi(U),\qquad
 K_{h,j}(U,V)=F_h(U\times V)/\pi(U).
\]
This is stationary for \(\pi_j\). Its coupling divergence \(c(K_{h,j})\) is at most \(c(h)\) by data processing. To check whole observed blocks, write \(E_j\) for conditional expectation onto cell-constant functions. The compressed operator (on step functions) is \(E_j P_h E_j\), and \(E_j\to I\) strongly on \(L^2(\pi)\). Uniform operator bounds give strong convergence of finite products of these compressed kernels interspersed with multiplication by fixed label indicators. Testing against 1 gives convergence of each observed word probability. On every fixed finite grid block this is total variation convergence of the \emph{entire} block law.

Choose \(h_m=2^{-m}\) and lengths \(L_m\) with \(L_mh_m\to\infty\). For each \(m\), choose \(j_m\) so that the length-\((L_m+1)\) observed block of \(K_m=K_{h_m,j_m}\) differs from the corresponding target grid block by at most \(\eps_m\downarrow0\) in total variation. No estimate uniform in block length is needed. The finite generator \(Q_m=(K_m-I)/h_m\) has exactly
\[
                     \sigma(Q_m)=c(K_m)/h_m\le C
\]
because its off-diagonal stationary fluxes are precisely rescaled cell fluxes, and diagonal divergence terms vanish. Uniformization realizes this CTMC as the discrete chain sampled at an independent Poisson clock \(N_t\) of rate \(1/h_m\).

On \([0,T]\) couple the two stationary observation blocks maximally. Given their respective blocks, sample the full discrete chain and the target at the specified times and nonnegative grid times; take the Poisson clock independent of the resulting pair. Put \(p(u)=\PP(Y_u\ne Y_0)\). For each fixed \(t\le T\), the probability that the chain output at \(N_t\) differs from \(Y_t\) is bounded by
\[
          \eps_m+\PP(N_T>L_m)+\E\, p(h_m N_t-t).
\]
Indeed, on block agreement without overflow the chain output is exactly \(Y_{h_m N_t}\). Now \(h_mN_t\to t\) in probability; the overflow term goes to zero, and the expectation does too since \(p\) is bounded and continuous at zero with \(p(0)=0\). Only countably many target coordinates beyond the observation tuple are needed. A union bound over the observation tuple gives convergence. By stationarity a translation covers tuples with negative times.
\end{proof}

Lemma~\ref{le:compact}, Proposition~\ref{pr:real} and finite compression now give, when \(B<\infty\),
\[
              B\le\sfd(Y)\le\inf_P\sse(P)\le B.
\]
The last witness is the constructed semigroup and hence attains the minimum. If \(B=\infty\), the lemma makes \(\sfd(Y)=\infty\), and a finite-cost exact model would contradict compression. This proves Theorem~\ref{th:main}. At value zero the minimizing stationary couplings equal their transposes for all times, so that \(P_t=P_t^*\). Compression of such a coupling preserves symmetry and the resulting CTMC is reversible. The converse follows by compression, proving Corollary~\ref{cor:zero}.

\section{Equality of relaxed costs on observed path space}\label{sec:path}
Use local weak Skorokhod \(J_1\) convergence of laws on \(D(\R,A)\), for the discrete metric on \(A\). Define \(\sj(Y)\) by the same finite-machine relaxation in this topology. This section assumes that the target admits a c\`adl\`ag version with the prescribed stationary law.

\begin{theorem}\label{th:path}
For stationary c\`adl\`ag finite-alphabet observations, \(\sj(Y)=\sfd(Y)\). This equality is of optimal costs, not of topologies or of all approximating sequences.
\end{theorem}
\begin{proof}
A c\`adl\`ag path into a finite discrete space has finitely many jumps on each compact interval. Its jump times have Lebesgue measure zero. By Fubini and stationarity there is zero probability of a jump at any deterministic time. Hence the coordinate evaluations of each fixed observation tuple are almost surely continuous for \(J_1\); weak path convergence implies fdd convergence. This gives \(\sfd\le\sj\), including the infinite-value case.

At finite value use the minimizing semigroup and the recovering sequence of Section~\ref{sec:compression}. Fix a deterministic window \([0,T]\). Extend the maximal block coupling by sampling the target path \(y\) conditional on its grid block and the discrete chain conditional on its observed block. Independently sample the Poisson clock. While the blocks agree and the clock stays in the block, the finite output agrees with \(y(hN_t)\), where \(h=h_m\). For \(0<\delta<1/4\) let the good-path event be that no jump on \([0,T+1]\) lies within \(2\delta\) of either endpoint 0 or \(T\), and any two jumps there are more than \(4\delta\) apart. Its probability tends to one as \(\delta\downarrow0\). This uses a.s. finiteness and continuity at deterministic endpoints, not integrability of the jump count.

If \(h\le\delta\), each visible jump of such a path on \([0,T]\) is detected by the next grid index, with displacement at most \(h\). Suppose \(\sup_{t\le T}|hN_t-t|\le\delta\). The clock, which visits each consecutive index, crosses each of these detecting indices exactly once and in order. At a crossing its scaled value equals the grid time, so the crossing and the true jump differ by at most \(\delta+h\). The endpoint margins exclude both omitted final jumps and extra visible jumps entering the window. Matching corresponding jump times and endpoints by an increasing piecewise-linear homeomorphism gives displacement at most \(2\delta\) and zero discrepancy between the matched symbols. This is exactly the uniform time-change criterion for \(J_1\) convergence.

For \(L_mh_m>T+2\delta\) clock overflow is impossible on this event. Doob's inequality for \(hN_t-t\) gives the bound \(4hT/\delta^2\) for the failure probability of the clock event. In the usual \(J_1\) time-displacement metric the probability of distance greater than \(2\delta\) is thus at most
\[
         \eps_m + \PP(\text{good-path event fails})+
                        4 h_mT/\delta^2 .
\]
First let \(m\to\infty\), then \(\delta\downarrow0\). This proves weak convergence on \([0,T]\). By stationarity it holds on each centered compact interval. Restriction to an increasing sequence of such intervals, whose endpoints are almost surely continuity points of the limit, characterizes local weak convergence. Indeed the restrictions to nested windows are jointly tight in their countable product. Every product limit has the prescribed window marginals, hence almost surely no jumps at any integer endpoint. Restriction is continuous there, so the limit restrictions agree on overlaps, recover a single path, and identify its local law. The costs are at most \(\sfd\); this proves the reverse inequality.
\end{proof}

The equality would be false as a statement identifying convergence of given sequences. A reversible two-state chain with rates \(A\to B=1\) and \(B\to A=n\) spends fraction \(1/(n+1)\) of its time in \(B\). A union bound shows fdd convergence to constant \(A\). Yet its probability of at least one jump on \([0,T]\) is
\[
 1-\frac n{n+1}e^{-T}-\frac1{n+1}e^{-nT}\longrightarrow 1-e^{-T}.
\]
On a path containing a jump, no time change can match all labels to constant \(A\). All these chains have zero cost. Theorem~\ref{th:path} selects a recovering sequence, not a topology-independent compactness principle.

\Needspace{10\baselineskip}Nor does finite robust cost force the observed path hypothesis. Observe which semicircle contains a stationary Brownian motion on the circle (assign the boundary either way). The two boundary points have zero stationary mass, giving stochastic continuity of the labels. At the first boundary hit after time zero (an almost surely finite stopping time), the strong Markov property and immediate two-sided oscillation of Brownian motion imply visits to both open sides arbitrarily soon after the hit. These visits contain rational times, so changing individual-time versions cannot produce right limits there. This rules out a c\`adl\`ag modification. The reversible hidden diffusion and compression nevertheless give zero fdd cost. The rational-skeleton theorem does not require assigning a jump rate to this observation.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\Needspace{21\baselineskip}

\begin{thebibliography}{99}
\bibitem{aldous} D. J. Aldous, \emph{Exchangeability and related topics}, in \emph{\'Ecole d'\'Et\'e de Probabilit\'es de Saint-Flour XIII---1983}, Lecture Notes in Mathematics 1117, Springer, 1985, 1--198. \href{https://www.stat.berkeley.edu/users/aldous/Papers/me22.pdf}{Author's copy}.
\bibitem{graham} C. Graham, \emph{Convergence of multi-class systems of fixed possibly infinite sizes}, \href{https://arxiv.org/abs/0902.0539v1}{arXiv:0902.0539v1} (2009).
\bibitem{breugel} F. van Breugel, M. Mislove, J. Ouaknine and J. Worrell, \emph{Domain theory, testing and simulation for labelled Markov processes}, \href{https://people.mpi-sws.org/~joel/publications/lmpsimulation05.pdf}{author preprint} (2005).
\bibitem{grebik} J. Greb\'ik and I. Rocha, \emph{Fractional isomorphism of graphons}, \href{https://doi.org/10.1007/s00493-021-4336-9}{Combinatorica 42 (2022), 365--404}.
\bibitem{backhausz} A. Backhausz and B. Szegedy, \emph{Action convergence of operators and graphs}, Canad. J. Math. 74 (2022), 72--121. \href{https://arxiv.org/abs/1811.00626}{arXiv:1811.00626}.
\bibitem{inflation} M. Navascu\'es and E. Wolfe, \emph{The inflation technique completely solves the causal compatibility problem}, J. Causal Inference 8 (2020), 70--91. \href{https://arxiv.org/abs/1707.06476}{arXiv:1707.06476}.
\bibitem{schubr} S. Schubr, \emph{Unattained entropy production infima for exact observations of finite Markov chains}, \href{https://research.luminaryoddities.org/LO-2026-0849/v/1}{Luminary Research Archive, LO-2026-0849, edition 1} (29 December 2026).
\bibitem{skinner} D. J. Skinner and J. Dunkel, \emph{Improved bounds on entropy production in living systems}, Proc. Natl. Acad. Sci. USA 118 (2021), e2024300118. \href{https://doi.org/10.1073/pnas.2024300118}{doi:10.1073/pnas.2024300118}.
\bibitem{aznagulov} M. Aznagulov, \emph{Thermodynamic realizability of hidden Markov processes: attainment, observable certificates, an architecture-independent floor, and the price of architecture}, \href{https://arxiv.org/abs/2609.14623v2}{arXiv:2609.14623v2} (2026).
\bibitem{wang} Z. Wang, \emph{Minimum dissipation for a reversible binary signal. A strict gap between exact and approximate realization}, \href{https://hexagonmath.org/2612.08559v1}{Hexagon 2612.08559v1} (2026).
\bibitem{dacosta} L. Da Costa and G. A. Pavliotis, \emph{The entropy production of stationary diffusions}, J. Phys. A: Math. Theor. (2023), \href{https://arxiv.org/abs/2212.05125v3}{arXiv:2212.05125v3}.
\end{thebibliography}
\end{document}